\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.78in,headheight=15pt,headsep=19pt,footskip=29pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{21,62,86}
\definecolor{tone}{RGB}{71,83,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,filecolor=ink,
 pdftitle={Counting integer moments by determinants of polynomial shifts},
 pdfauthor={Apollo Huang},pdfsubject={Power sums, cyclotomic polynomials and determinants of shifts.},bookmarksnumbered=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Sset}{\mathcal S}
\newcommand{\T}{\mathcal T}
\newcommand{\cE}{\mathcal E}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\mm}{\mathfrak m}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries Counting integer moments by determinants\\[2pt] of polynomial shifts\par}
\vspace{.7em}
\begingroup
\renewcommand{\thefootnote}{\ensuremath{\ast}}
{\large Apollo Huang\footnote{%
\href{mailto:apollo@gradprop.org}{apollo@gradprop.org}}\par}
\endgroup
\end{center}
\vspace{.4em}
\begin{abstract}
We count vectors of power sums of orders $0$ through $L-1$ on $M$ consecutive integers with multiplicities at most $P$. Write $J_N(G)$ for the logarithmic volume of the coefficient shifts of $G$ in length $N$. For $1\le L\le M$, $M\ge2$, $P\ge M^\varepsilon$ and $M\le N\le2M$, we characterize the logarithmic count up to factors depending only on $\varepsilon>0$. It is comparable to the infimum of $J_N(G)+d\log(MP)$ over primitive integer polynomials of degree $d<M$ divisible by $(z-1)^L$, capped at $M\log(P+1)$. At $P=M=L^2$ the minimum of $J_{2M}(G)+d\log M$ over cyclotomic products in this class has order $L^2\log L/\log\log L$. A matching lower bound for the logarithm of the unrestricted count remains open. The upper construction averages cyclotomic multiplicities before estimating a single volume. It also recovers a ternary vanishing bound implicit in work of Ke Yu.
\end{abstract}

\begin{quotation}
\small\noindent\textbf{Preprint.} Apollo Huang directed the research. AI systems developed substantial parts of the proofs and generated most of the text. Separate AI reviewers checked the arguments. No independent human verification is reported. See \hyperref[sec:methods]{Research process and verification}.
\end{quotation}

\section{How many moment vectors occur?}\label{sec:start}
Two different subsets of the integers can have the same size, sum and sum of squares. For example $\{0,4,5\}$ and $\{1,2,6\}$ both give $(3,9,41)$. Their difference is encoded by
\[
             1-z-z^2+z^4+z^5-z^6 .
\]
The polynomial has a triple zero at one, since the sums of cubes differ. A zero of order at least $L$ corresponds in just this way to equality of the power sums of orders $0,\ldots,L-1$. How much smaller is the joint count than the product of the coordinate ranges? We relate it to the volume of shifts of a polynomial common to the differences of inputs with equal moments.

For positive integers $L,M,P$ define
\begin{equation}\label{eq:set}
 \Sset_{L,M,P}=\left\{\left(\sum_{x=0}^{M-1} b_x\binom{x}{j}\right)_{0\le j<L}
                 : b_x\in\{0,\ldots,P\}\right\}.
\end{equation}
These coordinates are the coefficients through degree $L-1$ of $\sum_x b_x(1+t)^x$. The change from ordinary powers, including $x^0=1$, is triangular and invertible over $\Q$. Translation of the interval also preserves the count. All logarithms are natural. Write
\[
              D=\log L,\qquad \T_L=\frac{L^2D}{\log D}
\]
when $L$ is large.

\begin{theorem}[Moment count]\label{th:count}
For any fixed $A,B\ge0$, uniformly for $1\le M\le L^2D^A$ and $1\le P\le\exp(D^B)$,
\begin{equation}\label{eq:count}
                   \log|\Sset_{L,M,P}|\ll_{A,B}\T_L
\end{equation}
as $L\to\infty$.
\end{theorem}

\begin{corollary}[Ternary coefficients, implicit in {\cite[Section~3]{Yu}}]\label{cor:tern}
There is an absolute $c>0$ such that for every sufficiently large integer $N$ a nonzero $F\in\Z[z]$ of degree below $N$ with coefficients in $\{-1,0,1\}$ satisfies
\[
                \ord_{z=1}F\ge c\sqrt{\frac{N\log\log N}{\log N}}.
\]
Equivalently there are two disjoint nonempty subsets of $\{0,\ldots,N-1\}$ with equal power sums of every integer order $0\le j<c\sqrt{N\log\log N/\log N}$.
\end{corollary}
\begin{proof}
Take $P=1$, $M=N$ and $L=\lceil c\sqrt{N\log\log N/\log N}\rceil$. Then $N\le L^2D^2$ eventually. With the constant $C$ from Theorem~\ref{th:count} for $(A,B)=(2,0)$, the logarithmic count is at most $(Cc^2/2+o(1))N$. Fix $c$ so that $Cc^2/2<\log 2$. Two of the $2^N$ binary lists coincide in all $L$ entries of \eqref{eq:set}. Subtracting gives the polynomial. Its positive and negative supports have equal cardinality and neither is empty.
\end{proof}

At $M=P=L^2$ the coordinate ranges give $\prod_{j<L}(1+P\binom M{j+1})$ as an upper bound, with logarithm of order $L^2\log L$. For $P=1$ on this grid even the input count suffices. The corollary uses a longer grid.

\subsection{Precedents and scope}
Yu \cite[Section~3, (22)--(25)]{Yu} counts the vectors \eqref{eq:set} for $P=1$ in a particular range. Put $\ell=\log 2$ and take his large parameter $x=\lfloor\exp(\exp(N\ell/4))\rfloor$. His choices (23) give $n\sim N/2$ and $m\sim\sqrt{\ell N\log\log N/\log N}$. By (25) two distinct subsets of $n$ sites agree in their first $m$ moments. Subtract and pad to length $N$. This gives Corollary~\ref{cor:tern} and the corresponding upper bound for the degree in Section~\ref{sec:end}.

For fixed $P$ and $M\le L^2D$, Yu's Lemma~2 also gives the upper bound in \eqref{eq:count}. For binary inputs pad to $n=\lceil L^2D\rceil$ and expose the coordinates in order. After a common prefix of length $j$, two inputs differing at the next entry give a ternary difference of order exactly $j$. For $L/\log D\le j<L$, put $K=\log j$, $r=\log K$. Then $K\sim D$, $r\sim\log D$ and
\[
              K/r^2\le D\le n/j^2\le 2D(\log D)^2\le Kr^6 .
\]
The log spacing is at least $jK-O(jK/r)$ by \cite[Lemma~2]{Yu}. The entries range from zero to $\binom{n}{j+1}$, whose logarithm is at most $jK+O(jr)$. Dividing the range by the spacing and adding one gives a logarithmic cost $O(jD/\log D)$ per entry. The earlier entries together cost $O(L^2D/(\log D)^2)$ by their ranges. A fixed number of binary layers handles fixed $P$.

Yu's spacing method also suggests an extension to growing alphabets by lowering the upper cutoff in his graph of squarefree orders. We claim no priority for the counting scale, parameter range or ternary consequence. Our volume argument produces an explicit cyclotomic trial polynomial with a bound on its degree.

Borwein and Erd\'elyi \cite[Problem 1]{BE} ask for the largest ternary multiplicity. The earlier bounds in \cite[Theorems 2.4 and 2.7]{BEK} are $\sqrt{N/\log N}$ and $\sqrt N$ up to constants. Dubickas \cite[pp.~812--814, proof following (9) and deduction of (3)]{Dub} counts binomial sums separately. Section~5 of the paper on full signs \cite{Diderot} obtains an auxiliary ternary relation by pigeonholing lists of power sums. Complex alphabets \cite{McB,Wer} have different constraints.

Amoroso \cite[Lemmas 1--2 and Proposition 1]{Amo} gives both directions of the local prime-power interactions. His Theorem~2 bounds log height on the scale $(L^2/N)\log(N/L)$, which grows at the parameters of Corollary~\ref{cor:tern}. Kishimoto \cite[Theorem 3, (2.1) and Proposition 1]{Kis} uses these inequalities with nonvanishing at a fixed primitive root.

\subsection{The determinant problem}
For $G\in\Z[z]$ of degree $d<N$, let $B_N(G)$ have the coefficient columns of $z^jG$, $0\le j<N-d$, padded to length $N$. Put
\begin{equation}\label{eq:J}
 J_N(G)=\tfrac12\log\det\big(B_N(G)^\top B_N(G)\big).
\end{equation}
This is the log volume of the columns. The Gram matrix is Toeplitz. Call $G$ primitive if the gcd of its coefficients is one. Let $\mathcal G_{L,M}$ denote the primitive polynomials of degree $d<M$ divisible by $(z-1)^L$.

\begin{theorem}[A determinant characterization]\label{th:char}
Fix $\varepsilon>0$. For integers $M\ge2$, $1\le L\le M$, $P\ge M^\varepsilon$ and $M\le N\le2M$,
\begin{equation}\label{eq:char}
 \log|\Sset_{L,M,P}|\asymp_\varepsilon
 \min\left\{M\log(P+1),\ \inf_{G\in\mathcal G_{L,M}}
          \big(J_N(G)+d\log(MP)\big)\right\}.
\end{equation}
The empty infimum is $+\infty$.

For any integer $P\ge1$, suppose two distinct inputs have equal moments. Let $G$ be the primitive gcd of the nonzero differences over all such pairs, viewed as polynomials. Then $G\in\mathcal G_{L,M}$. With $d=\deg G$, for every positive integer $t$ satisfying $(P+1)^t\ge(3M-d)P$,
\[
        J_{2M}(G)+d\log(MP)\le 2t\log|\Sset_{L,M,P}|.
\]
\end{theorem}

Each admissible polynomial gives an upper bound. For the converse the bounded differences span the multiples of their gcd after shifting in length $2M$. At length $M$ spanning can fail even though the comparison holds. In Section~\ref{sec:rank} the rank at $M=14$, $L=8$ rises from four to five as $P$ passes from 19 to 20.

\begin{theorem}[Determinants on the square grid]\label{th:det}
Let $L$ be sufficiently large, $M=L^2$, $N=2M$ and $G\in\mathcal G_{L,M}$. Write $m_\alpha$ for the multiplicity of a root $\alpha$. Let $k=k(G)$ be the greatest multiplicity of a nonzero root that is not a root of unity, taking zero if there is none. Define
\[
              r=r(G)=\sum_{\alpha\ne0}\min(k,m_\alpha),
\]
summing over distinct nonzero roots. Then
\begin{equation}\label{eq:penalty}
               J_N(G)+(d+kr)D\gg \T_L .
\end{equation}
For each fixed $C>0$,
\begin{equation}\label{eq:degree}
 d\le C M(\log D)^3/D^4\qquad\Longrightarrow\qquad J_N(G)\gg_C \T_L .
\end{equation}
There exist cyclotomic products in $\mathcal G_{L,M}$ with $d\le M/D^6$ and $J_N(G)\ll \T_L$.
\end{theorem}

Trimming up to $k$ copies from each nonzero root removes precisely $r\le d$ degrees. At $P=M=L^2$ and $N=2M$, the cost in \eqref{eq:char} is $J_{2M}(G)+2d\log M$, comparable to $J_{2M}(G)+d\log M$. On cyclotomic products the minimum of either cost has order $\T_L$, with arbitrary orders and multiplicities subject to the degree constraint. The same holds on $k(G)\le K$ for any fixed $K\ge0$, since $kr\le Kd$. The converse gives no fixed bound on $k$ for the gcd. Thus $\log|\Sset_{L,M,M}|=o(\T_L)$ along a sequence with $M=L^2$ would force $k$ to tend to infinity for these gcds. We give precise necessary conditions in Section~\ref{sec:end}.

The determinant characterization uses a recurrence lattice. Dubbini and Monge \cite[Lemma 2]{DM} bound Gram determinants for a fixed recurrence as the window grows. Astra and Ou \cite[Section~5, (5)]{AO} study growing degrees under a fixed coefficient cap and use the Mahler measure estimate also used in Section~\ref{sec:trim}. For Toeplitz determinants, Claeys and Krasovsky \cite{CK} treat two merging singularities and Fahs \cite[Theorem 1.1]{Fahs} any fixed number, uniformly in position. Here both the number of roots and their multiplicities can grow.

Sections~\ref{sec:vol}--\ref{sec:upper} prove Theorem~\ref{th:count} and the example in Theorem~\ref{th:det}. Section~\ref{sec:char} proves Theorem~\ref{th:char} separately. The lower bounds occupy Sections~\ref{sec:flow}--\ref{sec:trim}. None of the lower bounds is used to obtain the ternary polynomial.

\section{Counting through one remainder map}\label{sec:vol}
The first $L$ Taylor coefficients are determined by the remainder modulo any polynomial divisible by $(z-1)^L$. Enlarging the divisor increases the dimension of the remainder space. It can also make the attainable volume much smaller.

\begin{lemma}[An index and a box]\label{lem:box}
Let $C$ be an integral $d$ by $U$ matrix of rank $d$. Put $\Delta=\max_I|\det C_I|$, over $d$-column submatrices. Then
\[
            |C\{0,\ldots,P\}^U|\le \Delta(2UP+1)^d .
\]
\end{lemma}
\begin{proof}
Take a maximizing submatrix $W$. Cramer's rule gives that each entry of $W^{-1}C$ has modulus at most one. The image belongs to at most $|\det W|$ cosets of $W\Z^d$ in $\Z^d$. In each coset, applying $W^{-1}$ gives points of a translate of $\Z^d$ in $[-UP,UP]^d$.
\end{proof}

Let $G$ be monic integral of degree $d\le U$. Use as the columns of $C$ the coefficient vectors of $z^x\bmod G$ for $0\le x<U$, in ascending order of degree. The first $d$ columns form the identity. If $(z-1)^L$ divides $G$, two lists with the same image under $C$ have equal moments. For $U>d$ we also have
\begin{equation}\label{eq:minor}
                 \det(CC^\top)=\det(B_U(G)^\top B_U(G)).
\end{equation}
Indeed $CB_U(G)=0$. The two complementary systems of maximal minors agree up to signs and a common multiplier, by orthogonal complementation. That multiplier has absolute value one by the initial identity block and the complementary unit triangular block of the shifts. Now use Cauchy--Binet. A lattice version is given in Section~\ref{sec:char}.

Write $\Phi_n$ for the monic cyclotomic polynomial, $\varphi$ for Euler's totient and
\[
                 s_n=\sum_{p\mid n}\frac{\log p}{p-1}.
\]
Letters $p$ in prime sums always denote primes. We use the classical formulas \cite[Lemmas 1--2]{Amo}
\begin{align}
 \log|\disc\Phi_n|&=\varphi(n)(\log n-s_n),\label{eq:disc}\\
 \log|\Res(\Phi_n,\Phi_l)|&=
 \begin{cases}
 \varphi(n)\log p & l=np^a,\ a\ge1,\\
 0 & \text{otherwise}
 \end{cases}\qquad(n<l).\label{eq:res}
\end{align}
These include $n=1$, with discriminant one.

\begin{lemma}[The volume estimate]\label{lem:vol}
For $G=\prod_{n\le X}\Phi_n^{m_n}$ with nonnegative integer multiplicities and $1\le d=\sum_n\varphi(n)m_n\le U$, the preceding matrix satisfies
\begin{equation}\label{eq:vol}
\begin{split}
 \log\Delta \le {}&\tfrac d2\log d+
 \tfrac12\sum_{m_n>0}\varphi(n)m_n^2
          \left(\log\frac U{n m_n}+s_n+C_0\right)\\
 &-\sum_{np^a\le X}\varphi(n)m_nm_{np^a}\log p
\end{split}
\end{equation}
for an absolute $C_0$. Here and below $a\ge1$ in prime-power sums.
\end{lemma}
\begin{proof}
At a primitive root $\xi$ of order $n$ take the $m_n$ rows indexed by $0\le j<m_n$ of the matrix
\[
                T_{(\xi,j),x}=\binom{x}{j}\xi^{x-j}.
\]
These are coefficients of the Taylor expansion about $\xi$. For $T_0$ the first $d$ columns, $T=T_0 C$. The absolute determinant of $T_0$ equals the product of $|\xi-\eta|^{m_n m_l}$ over unordered pairs of distinct roots of orders $n,l$, allowing $n=l$. To see the normalization, split each root into a cluster of distinct nodes, divide the Vandermonde determinant by each internal Vandermonde, and take limits. The divided differences converge to derivatives divided by $j!$, exactly the rows above. Therefore
\[
 \log|\det T_0|=
 \tfrac12\sum_n\varphi(n)m_n^2(\log n-s_n)
 +\sum_{np^a\le X}\varphi(n)m_nm_{np^a}\log p .
\]
The factor $1/2$ applies only within one order.

For any $d$ columns the row norms are at most $\sqrt d$ for $j=0$ and $\sqrt d(eU/j)^j$ for $j\ge1$. For $1\le m\le U$,
\[
 \sum_{1\le j<m} j\log(eU/j)\le \tfrac12 m^2\log(U/m)+O(m^2),
\]
since $t\log(1/t)$ is bounded on $(0,1]$. Apply Hadamard's inequality to $T_I$ and divide by $|\det T_0|$.
\end{proof}

\section{Averaging over prime cutoffs}\label{sec:upper}
The negative sum in \eqref{eq:vol} pays for most of the diagonal term. The balance depends on both directions of the prime-power relation.

For $1\le n\le X\le L$ define
\[
 \pi_n=\frac{\varphi(n)}{n^2},\qquad
 c_{n,np^a}=\frac{\pi_n\log p}{p^aD}\quad(np^a\le X).
\]
Regard $c$ as symmetric, zero elsewhere. For functions on these integers put
\begin{align}
 \cE(f,g)&=\sum_{n<l}c_{n,l}(f_n-f_l)(g_n-g_l),\label{eq:energy}\\
 Q(f,g)&=\sum_n\pi_n(1+s_n/D)f_ng_n
          -\sum_{n<l}c_{n,l}(f_ng_l+f_lg_n).\label{eq:Q}
\end{align}
We use the elementary Mertens estimates for $y\ge1$,
\begin{equation}\label{eq:mertens}
 \sum_{p^a\le y}\frac{\log p}{p^a}=\log y+O(1),\qquad
 \prod_{p\le y}(1-1/p)^{-1}\asymp\log(2y).
\end{equation}
For completeness, $\sum_{n<p\le2n}\log p\le\log\binom{2n}n\le 2n\log2$ gives $\sum_{p\le y}\log p\ll y$ by dyadic summation. Summing over powers gives $\sum_{p^a\le y}\log p\ll y$, since the higher powers contribute $O(\sqrt y\log(2y))$. Expand $\log(\lfloor y\rfloor!)$ as $\sum_{p^a\le y}\lfloor y/p^a\rfloor\log p$ and replace each floor, at total cost $O(y)$. Integral comparison for the factorial gives the first estimate. Higher powers in the weighted sum contribute $O(1)$, so partial summation gives $\sum_{p\le y}1/p=\log\log y+O(1)$ for $y\ge2$. Expanding the logarithm proves the second estimate.

\begin{lemma}[Row sums]\label{lem:row}
Write $U(y)=\sum_{p^a\le y}(\log p)/p^a$. Then
\begin{equation}\label{eq:row}
 \frac{D}{\pi_n}\sum_{l<n}c_{l,n}=\log n+s_n,\qquad
 \frac{D}{\pi_n}\sum_{l>n}c_{n,l}=U(X/n).
\end{equation}
Consequently $\sum_l c_{n,l}\ll\pi_n$ and
\begin{equation}\label{eq:energyid}
 Q(f,g)=\cE(f,g)+\frac1D\sum_n\pi_n\big(D-\log n-U(X/n)\big) f_ng_n .
\end{equation}
\end{lemma}
\begin{proof}
If $p^b\Vert n$, removing $p^a$ contributes $\log p$ for $1\le a<b$ and $p\log p/(p-1)$ for $a=b$ after normalization. This is the entire correction $s_n$ once summed over primes. The second sum is immediate. Expand \eqref{eq:energy} and use $s_n\le\log n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:count}]
Padding with zeros embeds the image for $M<L^2$ in the image for $M=L^2$. Thus we may take $M\ge L^2$. Set
\[
 K=\lceil B\rceil+6,\quad X=L/D^K,\quad
 J=\lfloor\tfrac14\log_2D\rfloor,\quad v_i=2^{-i}\quad(1\le i\le J).
\]
Take $L$ large enough that $J\ge1$. Let $e_i(n)$ indicate the absence of a prime divisor at most $L^{v_i}$. In particular $e_i(1)=1$. Repeated primes are allowed. By \eqref{eq:mertens},
\begin{equation}\label{eq:rough}
 \sum_{e_i(n)=1}\pi_n\le
 \prod_{L^{v_i}<p\le L}(1-1/p)^{-1}\ll1/v_i .
\end{equation}
For $i\le j$, every divisor of a site in $e_i$ belongs to $e_j$. Group the terms of $Q(e_i,e_j)$ by the endpoint in $e_i$. Using the downward row sum gives
\begin{align*}
 Q(e_i,e_j)
 &=\sum_{e_i(n)=1}\pi_n\left(1-\frac{\log n}{D}
   -\frac1D\sum_{\substack{p>L^{v_j}\\p^a\le X/n}}\frac{\log p}{p^a}\right)\\
 &\ll_K v_j/v_i .
\end{align*}
Indeed the inner sum is at least $\log(X/n)-Dv_j-O(1)$ by retaining first powers, even when the interval is empty. The bracket is nonnegative for large $L$ by the upper estimate for $U(X/n)$, and is at most $v_j+O_K(\log D/D)$. Now use $v_J\ge D^{-1/4}$.

Now put
\begin{equation}\label{eq:profile}
 h=J^{-1}\sum_{i=1}^J e_i,\qquad
 m_n=\lfloor Lh_n/n\rfloor,\qquad u_n=nm_n/L .
\end{equation}
The mixed bounds decay as $2^{-|i-j|}$. Hence $Q(h,h)\ll_K1/J$. Both $u,h$ are supported on $e_J$, lie in $[0,1]$ and differ by at most $D^{-K}$. The absolute row sums of the matrix of $Q$ are $O(\pi_n)$ by Lemma~\ref{lem:row}. Thus
\[
                 Q(u,u)\le Q(h,h)+O(D^{-K}/v_J).
\]
The choice \eqref{eq:profile} gives $m_1=L$ and $d\le LX=L^2/D^K$. Apply Lemma~\ref{lem:vol} with $U=M$. At active sites
\[
                  \log\frac{M}{nm_n}\le D+A\log D+\log(1/u_n).
\]
Substitute in \eqref{eq:vol} and apply Lemma~\ref{lem:box}. After division by $L^2D$ the result is
\[
 \frac{\log|\Sset_{L,M,P}|}{L^2 D}
 \le\tfrac12 Q(u,u)+
 O_{A,B}\left(D^{-K}(1+D^{B-1})+\frac{\log D}{D v_J}\right).
\]
The first error covers the row lengths and box count. The second uses \eqref{eq:rough} and boundedness of $t^2\log(1/t)$ on $(0,1]$. Both errors are $o(1/J)$, which proves \eqref{eq:count}.
\end{proof}

For the example in Theorem~\ref{th:det}, use $K=6$ and $U=2L^2$ in the same construction. We have $\log\Delta\ll\T_L$. By \eqref{eq:minor} and Cauchy--Binet,
\[
            J_U(G)\le\log\Delta+\tfrac12\log\binom Ud\ll\T_L .
\]
This bound concerns the actual shifts and does not require a collision.

\section{From bounded differences to a determinant}\label{sec:char}
The upper bound uses any polynomial that forces the required vanishing. For the converse we start with the differences that actually occur. Their gcd supplies the polynomial, while the differences themselves supply short vectors for rounding.

For a rational subspace $W\subseteq\Q^N$, let $H(W)$ denote the covolume of $W\cap\Z^N$ in its real span, with $H(0)=1$. We use $H(W)=H(W^\perp)$. Indeed the exterior product of a basis of the saturated integral lattice is primitive, since the basis extends to a basis of $\Z^N$. Its Hodge dual is again integral and primitive and spans the complementary exterior line. It therefore agrees up to sign with the corresponding product for the complement. Their Euclidean norms are the covolumes.

For primitive $G$ let $W_N(G)=\ker B_N(G)^\top$ over $\Q$. The shift lattice is saturated. A rational quotient of an integral polynomial by a primitive divisor is integral by Gauss's lemma. Hence
\begin{equation}\label{eq:height}
                    \log H(W_N(G))=J_N(G).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:char}]
Write $S=\Sset_{L,M,P}$. We first allow every integer $P\ge1$. For $M\le N\le2M$ and $G\in\mathcal G_{L,M}$ take as rows of $C$ a lattice basis of $W_N(G)\cap\Z^N$. The $L$ binomial rows on all $N$ sites lie in $W_N(G)$ by differentiation at one. Pad the input with zeros to length $N$. Its $C$-image determines its moments. By Cauchy--Binet and \eqref{eq:height} every maximal minor of $C$ has modulus at most $e^{J_N(G)}$. Lemma~\ref{lem:box} gives
\[
            \log|S|\le J_N(G)+d\log(2NP+1).
\]
The other upper bound is $M\log(P+1)$ by the number of inputs.

\paragraph{The common divisor of the differences.}
Let $\mathcal F$ consist of all nonzero integral polynomials of degree below $M$ divisible by $(z-1)^L$ and with coefficients of magnitude at most $P$. These are exactly the nonzero differences between inputs with equal moments, since the positive and negative parts are permitted inputs. If $\mathcal F$ is empty the input bound is attained, which proves the required lower estimate in this case.

Otherwise let $G$ be the primitive gcd over $\Q$ of $\mathcal F$. Then $G\in\mathcal G_{L,M}$. On the original cube, equality of moments is equivalent to congruence modulo $G$. The forward implication follows from the gcd and the reverse from $(z-1)^L\mid G$. In particular,
\begin{equation}\label{eq:d}
                         (P+1)^d\le |S|
\end{equation}
by considering the first $d$ coefficients alone. Put $p=P+1$ and take any positive integer $t$ with $p^t\ge(3M-d)P$. We will prove
\begin{equation}\label{eq:lift}
               J_{2M}(G)+d\log(MP)\le 2t\log|S|.
\end{equation}

\paragraph{Spanning in length $2M$.}
The polynomials $z^iF$ for $F\in\mathcal F$, $0\le i\le M$, span the space of multiples of $G$ of degree below $2M$ over $\Q$. To see this, divide by $G$ and put $b=M-1-d$. Some quotient $A$ has degree $b$ since a nonzero member can be shifted up to degree $M-1$. If $b=0$ its shifts suffice. Otherwise choose a rational linear combination $B$ of the quotients such that $\gcd(A,B)=1$. Such a choice exists because the quotients have gcd one. For each irreducible factor of $A$ the combinations divisible by it form a proper subspace, and a finite union of proper subspaces cannot cover a rational vector space. For any $T$ of degree at most $M+b$, solve $UB\equiv T\bmod A$ with $\deg U<b$. Then $(T-UB)/A$ has degree at most $M$ since $\deg B\le b$. This proves the assertion.

\paragraph{Lifting integer points.}
Use $C$ as above at length $2M$ for this $G$. Its rows extend to a unimodular matrix by saturation, so $C\Z^{2M}=\Z^d$. Put
\[
 q=2M-d,\qquad H=p^t,\qquad a=qP/2,\qquad W=H-qP\ge MP .
\]
Fix $0<\delta<1/2$ and put $I=[a-1+\delta,H-a-\delta]$. Every integer point of $C I^{2M}$ lifts to an integer point of $[0,H-1]^{2M}$. Indeed, choose a real preimage $x\in I^{2M}$ and any integral preimage $y$. Expand $x-y$ in $q$ independent shifts from the spanning family above. They form a real basis of $\ker C$ and each has sup norm at most $P$. Rounding the coefficients to nearest integers gives an integral kernel vector within sup distance $a$ of $x-y$. Adding it to $y$ gives an integral lift in $[-1+\delta,H-\delta]^{2M}$, as required. No integral basis of short shifts is needed. For this rounding step see Astra and Ou \cite[p.~6, before (4)]{AO}.

\paragraph{Counting by translation.}
Put $Z=C[0,1]^{2M}$, $u=(a-1+\delta)C\mathbf1$ and $s=W-2\delta$. The image $C I^{2M}=u+(s+1)Z$ contains $u+v+sZ$ for every $v\in Z$ by convexity. These translates realize every offset modulo $\Z^d$. Choose a nonsingular matrix $V$ of $d$ columns of $C$. For $y\in\R^d$, multiply the coordinatewise fractional parts of $V^{-1}(y-u)$ by $V$. The resulting $v$ lies in $V[0,1)^d\subset Z$ and $u+v-y\in\Z^d$.

The mean number of integer points in $y+sZ$ for $y$ uniform in $[0,1)^d$ is $s^d\vol_d Z$, by integrating the sum of translated indicators. Since integer translations preserve this count, $C I^{2M}$ contains at least that many integer points. The zonotope volume formula \cite[Proposition~3.1]{Gover} and Cauchy--Binet give
\[
    \vol_d Z=\sum_{|I|=d}|\det C_I|
         \ge\sqrt{\det(CC^\top)}=e^{J_{2M}(G)} .
\]
Indeed, adding a nonzero segment increases volume by its length times the volume of the perpendicular projection of the previous sum, by integration along parallel lines. Induction on dimension and segment count gives the formula, since the new minors are exactly those using the added column. Zero columns contribute nothing.

Split each input with digits $0,\ldots,H-1$ into two length-$M$ blocks and expand each in $t$ base-$p$ layers. Each layer has $|S|$ possible residues modulo $G$. These $2t$ residues determine the full residue and hence the $C$-image. We use equivalence with moment equality only on the original cube. Thus $|S|^{2t}\ge(W-2\delta)^d\vol_d Z$ for every such $\delta$. Letting $\delta\downarrow0$ gives
\[
             |S|^{2t}\ge W^d\vol_d Z\ge (MP)^d e^{J_{2M}(G)} ,
\]
proving \eqref{eq:lift}. Only the numerical bound passes to the limit. Alternatively, taking $\delta=1/2$ in the lifting step gives a rational translate of $WZ$. After combining parallel segments, the full-dimensional terms in Ardila, Beck and McWhirter \cite[Proposition~3.1]{ABM} give $W^d\vol_d Z$ and the other terms are nonnegative.

\paragraph{Returning to length $N$.}
Increasing the length by one pads every old shift with a zero and adds a column whose final entry is the leading coefficient of $G$. Its distance from the old span is at least one, so $J_N(G)\le J_{2M}(G)$. Choose the least admissible $t$. Since $p^{t-1}\ge3M$ is sufficient, $t\le 2+\log(3M)/\log(P+1)$, bounded in terms of $\varepsilon$ for $P\ge M^\varepsilon$. This proves \eqref{eq:char}. For $P=M$, $(M+1)^2<(2M+1)M\le(3M-d)M\le(M+1)^3$. Thus $t=3$ and \eqref{eq:lift} gives $J_{2M}(G)+2d\log M\le6\log|S|$ whenever there is a collision.
\end{proof}

\subsection{A rank transition at the original length}\label{sec:rank}
Take $M=14$, $L=8$ and $14\le P\le20$. We show that the gcd is unchanged throughout this range. The bounded differences span four of its five available dimensions through $P=19$, and all five at $P=20$.

\paragraph{A common factor.}
Write $F=\sum_{i=0}^{13} f_i z^i\in\mathcal F$. Then $256\mid F(-1)$. If $F(-1)\ne0$, negate $F$ if necessary so that $F(-1)\ge256$. The deficits $c_i=20-(-1)^i f_i$ are nonnegative and sum to at most $24$. Since $\sum_i f_i(13-2i)^3=0$ by the vanishing moments,
\[
 20\cdot2702
 =20\sum_{i=0}^{13}(-1)^i(13-2i)^3
 =\sum_{i=0}^{13}(-1)^ic_i(13-2i)^3
 \le24\cdot13^3 ,
\]
a contradiction. Thus $F=GQ$ with
\[
 G=(z-1)^8(1+z),\qquad Q=\sum_{i=0}^4q_i z^i\in\Z[z].
\]
Here are five quotients and the heights of their products with $G$.
\[
 \begin{array}{c|c}
 (q_0,q_1,q_2,q_3,q_4)&\max_i|[z^i]GQ|\\ \hline
 (1,2,2,1,0)&9\\
 (1,1,1,1,1)&14\\
 (0,1,2,2,1)&9\\
 (1,2,3,2,1)&9\\
 (-2,-4,-4,-2,-1)&20
 \end{array}
\]
The first two quotients are $(1+z)(1+z+z^2)$ and $\Phi_5$, so they are coprime and $G$ is the gcd. The first four rows have determinant one on the first four columns.

\paragraph{The missing direction.}
Assume $P\le19$. Put $E_i=f_i-f_{13-i}$, $S_i=f_i+f_{13-i}$, so $|E_i|+|S_i|\le38$. Write
\[
 A=q_0-q_4,\quad B=q_1-q_3,\quad X=q_0+q_4,\quad Y=q_1+q_3.
\]
We claim $A=B$. The coefficients of $G$ are $(1,-7,20,-28,14,14,-28,20,-7,1)$. Multiplication gives
\[
 -2E_5-5E_6=198(A-B),\quad E_4=13A-21B,\quad E_6=-48A+42B .
\]
Thus $198|A-B|\le266$. If $A\ne B$, we may negate $F$ to get $B=A-1$. Now $|21-8A|\le38$ and $|-6A-42|\le38$, so $A=-2$ or $-1$.

If $A=-2$, then $E_4=37$. Hence $S_4$ is odd with $|S_4|\le1$, impossible since $S_4=15X-35Y+40q_2$ is divisible by five.

If $A=-1$, then $B=-2$, so $X$ is odd and $Y$ is even. Here $E_4=29$ and $E_6=-36$. Thus $|S_4|\le9$ and $|S_6|\le2$. But
\[
 S_6=-8X-14Y+28q_2,\qquad 30S_3+28S_4-25S_6=-220X .
\]
The first expression is divisible by four, so $S_6=0$ and $7\mid X$. The second gives $220|X|\le30\cdot38+28\cdot9<220\cdot7$, contradicting oddness.

This proves the claim. The first four rows therefore span the hyperplane $A=B$. The fifth has $A-B=1$, proving the rank transition. At every cap in the stated range one extra site suffices for spanning by shifts. Pad the first four rows to length six and append the shifts by $z$ of the second and third quotients. The determinant is one.

\section{A lower bound for the prime-power form}\label{sec:flow}
We now take $M=L^2$. To bound $J_N(G)$ from below we shall test only orders $n\le X=L/B_*$, where $B_*\ge10$ is a sufficiently large absolute constant. The polynomial may also have roots of higher orders.

\begin{lemma}[Decreasing prime paths]\label{lem:path}
For any real values $f_n$ on the positive integers through $X$,
\begin{equation}\label{eq:path}
 |f_1|^2\ll(\log D)\cE(f,f)+\frac1D\sum_{n\le X}\pi_n f_n^2 .
\end{equation}
\end{lemma}
\begin{proof}
Put $Z=\sum_{t\le X}1/t\asymp D$. Choose $t$ with probability $q_t=1/(tZ)$. Starting at $1$, multiply in its prime factors in nonincreasing order with repetitions. Let $I_{n,p}$ be the probability of crossing $n\to np$. Telescoping gives
\[
           f_1=\sum_t q_t f_t+\sum_{np\le X}I_{n,p}(f_n-f_{np}).
\]
The terminal cost is
\[
   \sum_t q_t^2/\pi_t=Z^{-2}\sum_{t\le X}1/\varphi(t)\ll1/D.
\]
Indeed the Euler factor for $1/\varphi$ is $1+p/(p-1)^2$, whose ratio to $(1-1/p)^{-1}$ is $1+O(p^{-2})$. Use \eqref{eq:mertens}.

An edge $n\to np$ requires that every prime of $n$ be at least $p$. The remaining multiplier has all prime factors at most $p$. Thus
\[
 I_{n,p}\le\frac{1}{Znp}\prod_{\substack{l\le p\\l\ {\rm prime}}}(1-1/l)^{-1}
             \ll\frac{\log p}{Dnp},\qquad
 \sum_{n:\,I_{n,p}>0}\frac1{\varphi(n)}\ll\frac{D}{\log p}.
\]
The second estimate uses the same Euler factors from $p$ to $X$, including the empty product for $n=1$. Consequently
\[
 \sum_{np\le X}\frac{I_{n,p}^2}{c_{n,np}}
 \ll \sum_{p\le X}\frac{\log p}{Dp}
                    \sum_{n:\,I_{n,p}>0}\frac1{\varphi(n)}
 \ll\sum_{p\le X}1/p\ll\log D .
\]
Cauchy--Schwarz on the two parts of the telescoping identity proves \eqref{eq:path}. Only first-power edges were needed.
\end{proof}

The terminal term in \eqref{eq:path} is necessary for constant functions. With increasing primes the first edge to $2$ alone has probability tending to $1/2$ and would cost order $D$.

\clearpage
\section{A circle grid with deleted points}\label{sec:grid}
We need a variable window because a zero root will shorten it in Section~\ref{sec:trim}. The test uses only small orders. All larger orders remain in the polynomial, and we must control their effect on the test.

\begin{proposition}\label{prop:cyc}
Suppose $G=\prod_l\Phi_l^{m_l}$ has degree $d<M$, $m_1\ge L/2$ and $M\le N-d$, $N\le2M$. Then
\[
                         J_N(G)+dD\gg\T_L .
\]
\end{proposition}

For $n\le X$ let
\begin{equation}\label{eq:clip}
           b_n=\min(m_n,\lfloor L/n\rfloor).
\end{equation}
An active center is a primitive root $\xi$ of order $n\le X$ with $b_n>0$. Write $b_\xi=b_n$, $m_\xi=m_n$. Put $q=N-d$, $K=\sum_\xi b_\xi\le d$ and $T=q+K$, so $M\le T\le N$. Use angles in turns. Rotate the $T$ equally spaced points by a common uniform phase and delete the $b_\xi$ closest points to each center. Denote the deleted and retained sets by $Z$ and $Y$.

The interval about $\xi$ has radius $r_\xi=b_\xi/(2T)\le1/(nL)$ and contains precisely $b_\xi$ points except at ties of probability zero. For distinct centers of orders $n,l$ the circular distance $\delta$ in turns is at least $1/(nl)$. Consequently $(r_\xi+r_\eta)/\delta\le2/B_*$. The intervals are disjoint and $|Y|=q$. The expected sum of any integrable test function over a deleted cluster equals $T$ times its integral over the interval in turns. Indeed, with common phase $u$ uniform on $[0,1)$, the nodes are $(j+u)/T$ in turns. Integrating their sum over $u$ gives $T$ times the circle integral, also after restriction to any one interval. The cluster sizes are fixed before the rotation. We never assume that their displacements are independent.

\subsection{The cost in the Vandermonde product}
For a finite subset $E$ of the unit circle put $V(E)=\prod_{\{\xi,\eta\}\subset E}|\xi-\eta|$, over unordered pairs of distinct points. Evaluating the $q$ shifts on $Y$ gives
\begin{equation}\label{eq:test}
 J_N(G)\ge \sum_{y\in Y}\log|G(y)|+\log V(Y)-\tfrac q2\log N .
\end{equation}
Indeed factor the shift matrix into an orthonormal frame times a square matrix of absolute determinant $e^{J_N(G)}$. On the frame the evaluation rows have length at most $\sqrt N$. Apply Hadamard's inequality and use the Vandermonde formula for the other expression for the evaluation determinant. Almost surely no grid point is a zero.

The full grid has product $T^{T/2}$ and the product of distances from each node to all others is $T$, by differentiating its defining polynomial. Eliminating the cross distances gives
\begin{equation}\label{eq:complement}
             \log V(Y)=(T/2-K)\log T+\log V(Z).
\end{equation}
Since $T=q+K$, the first term minus $(q/2)\log N$ equals
\[
                 -\tfrac K2\log T-\tfrac q2\log(N/T)\ge-O(dD).
\]
Indeed $K\le d$ and $q\log(N/T)\le q(N-T)/T\le d$.

Write $\ell_n=\log(N/b_n)$ at active orders. Within one cluster of size $b=b_n$, the distance at step $j<b$ is at least $4j/T$ for large $L$. Its internal log product is at least
\[
            -\binom b2\log(T/b)-O(b^2)
            \ge-\tfrac12 b^2\ell_n-O(b^2).
\]
Here $\sum_{j<b}(b-j)\log(b/j)=O(b^2)$ by integral comparison.

Between two clusters expand $\log|2\sin(\pi t)|$ at the difference of center angles. Let $\Delta_\xi$ be the sum of signed displacements in the interval about $\xi$, lifted to the real line there. The linear term is a constant times $b_\eta\Delta_\xi-b_\xi\Delta_\eta$, of mean zero by interval averaging. The distance of every intervening argument to the nearest integer is at least $\delta-r_\xi-r_\eta\ge4\delta/5$. Thus the second derivative is $O(\delta^{-2})$ even for intervals meeting the cut in angular coordinates. The absolute error in expectation from replacing the log distances by their center values is at most
\[
                 C b_\xi b_\eta(r_\xi+r_\eta)^2/\delta^2 .
\]
Charge each pair to the larger radius, say $r_\xi$. The disjoint other intervals have lengths $b_\eta/T$, are at distance comparable to $\delta$ from $\xi$, and lie outside a neighborhood of radius $c r_\xi$. Writing $\|t\|$ for distance to the nearest integer, we obtain
\[
 \sum_{\eta\ne\xi}\frac{b_\eta}{\delta_{\xi\eta}^2}
      \ll T\int_{c r_\xi\le\|t\|\le1/2}\frac{dt}{\|t\|^2}\ll T/r_\xi
\]
over one turn. Hence the total charge to $\xi$ is $O(b_\xi^2)$. Combining these bounds gives
\begin{equation}\label{eq:gridV}
\begin{split}
 \E\log V(Y)-\tfrac q2\log N\ge{}&
   -\tfrac12\sum_{\xi} b_\xi^2\ell_{\ord(\xi)}
   +\sum_{\xi<\eta} b_\xi b_\eta\log|\xi-\eta|\\
   &-O\left(dD+\sum_{\xi} b_\xi^2\right).
\end{split}
\end{equation}
Here $\ord(\xi)$ denotes the order as a root of unity and $<$ is any ordering of the centers.

\subsection{The logarithm on the retained grid}
The expected sum of $\log|G|$ over the full grid is zero. This follows from the circle mean of $\log|z-\eta|$ for each unit root $\eta$. Its logarithmic singularity is integrable. We must therefore upper bound the sum on the deleted points.

In this paragraph, a root on the boundary may be included among the crossings. For a root at its own center the distance is at most $2\pi r_\xi$, so its contribution to the negative deleted sum is at least $b_\xi(\ell_n-C)$ per copy. For another root $\eta$ outside this interval, concavity of $\log|2\sin(\pi t)|$ between consecutive integers gives an expected deleted sum at most $b_\xi\log|\xi-\eta|$ per copy. If the root is inside, this bound holds with an additional cost at most
\begin{equation}\label{eq:crosscost}
                      b_\xi\log(C r_\xi/\delta_{\xi\eta}).
\end{equation}
Indeed all the distances are then at most $4\pi r_\xi$ and the center distance is at least $4\delta_{\xi\eta}$. Only orders $l>X$ can cross, since for $l\le X$ all roots present are active and the intervals are disjoint.

\begin{lemma}[Orders beyond the cutoff]\label{lem:cross}
For one factor $\Phi_l$ of $G$ with $l>X$, both the sum of the center values weighted by $b_\xi$ and the sum of all crossing costs \eqref{eq:crosscost} are at most $O_{B_*}(\varphi(l)D)$.
\end{lemma}
\begin{proof}
Since $l\le2\varphi(l)^2\le2L^4$, $\log l=O(D)$. The bound on $l$ follows prime power by prime power, since $\varphi(p^a)^2/p^a\ge1$ except at $2$, where it is $1/2$. By \eqref{eq:res} the weighted sum of center values equals
\[
 \sum_{n=l/p^a\le X} b_n\varphi(n)\log p
 \le 2L\frac{\varphi(l)}{l}\log l\ll_{B_*}\varphi(l)D .
\]
Here $\varphi(n)/n\le2\varphi(l)/l$ on each such pair, and $\sum_{p^a\mid l}\log p=\log l$.

Write $R=l/L$. A primitive pair of angles $a/n,b/l$ has distance $h/(nl)$ with $h\ge1$ the least absolute residue in magnitude of $al-bn$ modulo $nl$. A crossing requires $h\le R$. For fixed $h,n$ and either sign, the congruence $al-bn\equiv\pm h\bmod nl$ has at most $g=(n,l)$ solutions in residue pairs, even before imposing primitivity. Indeed the map from $\Z/n\times\Z/l$ has image the multiples of $g$ and kernel of size $g$. Primitivity of $b$ now forces
\[
                         (h,l)=(bn,l)=(n,l).
\]
Thus $g$ is fixed by $h,l$ before summing over $n$. Write $n=gt$. Then $(t,l/g)=1$, the product $g b_n$ is at most $L/t$, and $r_\xi/\delta_{\xi\eta}\le R/h$. The total cost is bounded by
\[
        2L\sum_{h\le R}\log(CR/h)
               \sum_{\substack{t\le X/g\\(t,l/g)=1}}\frac1t .
\]
For $v\le2L^4$, \eqref{eq:mertens} gives
\[
 \sum_{\substack{t\le X\\ (t,v)=1}}\frac1t
 \le \prod_{\substack{p\le L\\p\nmid v}}(1-1/p)^{-1}
 \ll D\frac{\varphi(v)}v .
\]
At most four distinct prime divisors of $v$ exceed $L$ for large $L$, which accounts for the absolute constant. With $v=l/g$ we have $\varphi(v)/v\le(\varphi(l)/l)h/\varphi(h)$, since every missing prime divides $h$. Finally
\[
            \sum_{h\le R}\frac h{\varphi(h)}\log(CR/h)\ll R
            \qquad(R\ge1).
\]
Indeed $h/\varphi(h)=\sum_{j\mid h}\mu(j)^2/\varphi(j)$ with $\mu$ the M\"obius function. The unweighted partial sums are $O(R)$ since $\prod_p(1+1/(p(p-1)))$ converges. Sum over dyadic intervals to insert the logarithm. This proves the claim, and there are no crossings for $R<1$.
\end{proof}

Summing the lemma with multiplicities costs $O_{B_*}(dD)$. With the ordered sum below restricted to distinct active centers, we obtain
\begin{equation}\label{eq:gridG}
\begin{split}
 \E\sum_{y\in Y}\log|G(y)|\ge {}&
  \sum_\xi m_\xi b_\xi(\ell_{\ord(\xi)}-C)
     -\sum_{\xi\ne\eta} b_\xi m_\eta\log|\xi-\eta|
     -O_{B_*}(dD).
\end{split}
\end{equation}

\subsection{The rounding error has a degree bound}
\begin{proof}[Proof of Proposition~\ref{prop:cyc}]
Restrict $m$ to orders $n\le X$. On these orders define the symmetric form
\begin{equation}\label{eq:A}
\begin{split}
 A(v,w)={}&\sum_n\varphi(n)v_nw_n(\ell_n-C_1-\log n+s_n)\\
 &-\sum_{np^a\le X}\varphi(n)\log p\,(v_nw_{np^a}+v_{np^a}w_n),
\end{split}
\end{equation}
using $\ell_n=\log(Nn/L)$ at inactive orders. Formulas \eqref{eq:test}, \eqref{eq:gridV} and \eqref{eq:gridG}, followed by \eqref{eq:disc}--\eqref{eq:res}, give
\begin{equation}\label{eq:boundA}
           J_N(G)+O_{B_*}(dD)\ \ge\ A(m,b)-\tfrac12 A(b,b).
\end{equation}
For the same order the ordered sum of log distances is the log discriminant. For two orders, both orientations occur in \eqref{eq:gridG} and just one in \eqref{eq:gridV}. The remaining errors of size $O(\sum_n\varphi(n)m_nb_n)$ are absorbed by choosing $C_1$ sufficiently large, since $m_nb_n-b_n^2/2\ge m_nb_n/2$. This choice is absolute for $B_*\ge10$. The error from Lemma~\ref{lem:cross}, whose constant can depend on $B_*$, is charged separately to $dD$.

In the coordinates $v_n=Lf_n/n$, $w_n=Lg_n/n$, the row sums \eqref{eq:row} give
\begin{equation}\label{eq:resid}
 \frac{A(v,w)}{L^2D}=\cE(f,g)+\sum_n\pi_n h_n f_ng_n,\qquad
 D h_n=\ell_n-C_1-2\log n-U(X/n).
\end{equation}
Since $\ell_n\ge\log(Ln)$, we have $Dh_n\ge\log B_*-C_1-O(1)$. Fix $B_*$ large enough that $Dh_n\ge1$ everywhere.

For $v=m$, $w=b$, put $e=f-g\ge0$. The values of $g$ lie in $[0,1]$ and $g_1\ge1/2$. Lemma~\ref{lem:path} applied to \eqref{eq:resid} shows $A(b,b)\gg\T_L$. The floor in \eqref{eq:clip} can reverse the order of normalized entries. For example, for odd $L$ take $m_1=L$ and $m_2=(L+1)/2$. Then $f_2>f_1$ but $g_2<g_1$. We must account for this in $A(m-b,b)$. At every endpoint with $e_n>0$, the cap is attained and $g_n\ge1-n/L$. Hence
\[
 \cE(e,g)=\sum_n e_n\sum_l c_{n,l}(g_n-g_l)
 \ge-\sum_n e_n\frac nL\sum_l c_{n,l}
 \ge -C\sum_n\pi_n e_n\frac nL .
\]
The last inequality uses Lemma~\ref{lem:row}. Since $e_n\le nm_n/L$, this gives $\cE(e,g)\ge-Cd/L^2$. The diagonal term in \eqref{eq:resid} is nonnegative. Thus $A(m-b,b)\ge-O(dD)$. Now
\[
             A(m,b)-\tfrac12 A(b,b)=\tfrac12 A(b,b)+A(m-b,b).
\]
This and \eqref{eq:boundA} prove the proposition.
\end{proof}

\section{Removing repeated roots by a rational intersection}\label{sec:trim}
A determinant can decrease when a factor is added. For instance the Gram determinants at length eight for $(z-1)^2$ and $(z-1)^2(z+1)$ are respectively $336$ and $160$. We use a different comparison that lowers all multiplicities together.

\begin{lemma}[Trimming]\label{lem:trim}
Suppose $G$ is primitive of degree $d<N$, $G(0)\ne0$, and it has $s$ distinct complex roots with multiplicities $m_\alpha$. For an integer $k\ge0$ let $G_k$ retain multiplicity $(m_\alpha-k)_+$ at each root, with primitive integral normalization. Write $r=d-\deg G_k$. If $d+ks\le N$, then
\begin{equation}\label{eq:trim}
             J_N(G_k)\le 2J_N(G)+kr\log N.
\end{equation}
\end{lemma}
\begin{proof}
The rule treats all roots of each irreducible factor over $\Q$ alike. Write $W=W_N(G)$. For the diagonal matrix $R$ with entries $1,2,\ldots,N$ we claim
\begin{equation}\label{eq:inter}
                  \{v\in W:R^kv\in W\}=W_N(G_k).
\end{equation}
Over $\C$ the elements of $W$ are exactly the sequences $\sum_\alpha\alpha^xP_\alpha(x)$ for $0\le x<N$ and $\deg P_\alpha<m_\alpha$. Indeed the Taylor rows annihilate all shifts and form a basis by confluence. For nonzero roots, changing from those rows to ordinary powers of $x$ is invertible. The same independence holds up to multiplicities $m_\alpha+k$ on the first $d+ks$ sites. Multiplication by $(x+1)^k$ raises each nonzero component degree by exactly $k$. Uniqueness of the enlarged expansion now gives \eqref{eq:inter}, also over $\Q$.

Once \eqref{eq:inter} is known, the height bound also follows from \cite[Lemma~3.2, (9)]{Entropy} by taking both spaces to be $W$ and the map to be $R^k$. Indeed the dimension increment is $r$ and the log covolume of $W+R^kW$ is nonnegative. We give the direct volume argument.

Put $W'=W_N(G_k)$. Choose a lattice basis $u$ of $W'\cap\Z^N$ and extend it by $r$ vectors $v$ to a lattice basis of $W\cap\Z^N$. Such an extension exists because the smaller lattice is saturated in the larger one. We use $u,v$ for the two column blocks. Note that $r=\sum_\alpha\min(k,m_\alpha)\le ks$, so $d+r\le N$.

By \eqref{eq:inter}, the columns
\[
                            [\,u,\ v,\ R^kv\,]
\]
are independent. Indeed a linear combination of the last block in $W$ would come from a combination of $v$ in $W'$. Their volume is at least one by Cauchy--Binet and integrality. No index-one assumption on this block is needed.

Let $P$ be orthogonal projection onto the real span of $W'$. Set $v_\perp=(I-P)v$. We may replace the last block by $R^kv_\perp$ without changing the volume, since $R^kPv$ lies in the span of the first two blocks by \eqref{eq:inter}. Projecting the second block off the first gives $\vol(v_\perp)=H(W)/H(W')$. Bounding the volume of the concatenation by the product of the block volumes gives
\[
  1\le \vol[\,u,\ v,\ R^kv_\perp\,]
        \le H(W)\vol(R^kv_\perp)
        \le N^{kr}\frac{H(W)^2}{H(W')}.
\]
Empty blocks have volume one. Here $R^k$ has operator norm $N^k$ and acts on only $r$ columns in the last bound. Taking logarithms and applying \eqref{eq:height} proves \eqref{eq:trim}.
\end{proof}

\paragraph{One site too few.}
Even \eqref{eq:trim} can fail at $N=d+ks-1$. Take $G=(z^2-1)^m$, $k=1$, $N=2m+1$. Then $s=r=2$ and $G_1=(z^2-1)^{m-1}$. Set $C=\binom{2m-2}{m-1}$. The single shift of $G$ has squared norm $\binom{2m}m$. The three shifts of $G_1$ have squared norms $C$. Adjacent shifts have disjoint supports and the outer two have inner product $-\binom{2m-2}m=-C(m-1)/m$ by Vandermonde's identity. Thus
\[
       e^{2J_N(G_1)}=C^3(2m-1)/m^2,\qquad
       N^{2kr} e^{4J_N(G)}=(2m+1)^4\binom{2m}m^2 .
\]
As $\binom{2m}m<4C$ and $C$ grows exponentially, the first quantity eventually exceeds the second. Here $k$ is the free parameter in Lemma~\ref{lem:trim}.

\begin{proof}[Proof of the lower estimates in Theorem~\ref{th:det}]
First write $G=z^tG_0$ with $G_0(0)\ne0$. Deleting the initial zero rows gives $J_N(G)=J_{N-t}(G_0)$. Put $k=k(G)$ and $r=r(G)$. Neither changes on deleting the zero root. Let $s$ count the distinct roots of $G_0$. If $\deg G_0+ks>N-t$, then $k\ge1$ and $kr\ge ks>N-d\ge M$. If $k>L/2$, the root at one alone contributes at least $L/2$ to $r$, so $kr\ge M/4$. In either case \eqref{eq:penalty} follows from $J_N(G)\ge0$.

Otherwise trim $G_0$ by $k$ at length $N-t$. The result is up to sign a product of cyclotomic polynomials, since the minimal polynomial over $\Q$ of a primitive root of order $l$ is $\Phi_l$. It retains order at least $L/2$ at one. The remaining window has $N-d+r\ge M$ shifts. Proposition~\ref{prop:cyc} and Lemma~\ref{lem:trim} give
\[
 \T_L\ll J_{N-t}((G_0)_k)+(d-t-r)D
 \le 2J_N(G)+kr\log(N-t)+(d-t-r)D .
\]
Since $\log(N-t)\le 2D+\log 2$, this proves \eqref{eq:penalty}.

Write $\mm(G)$ for the logarithmic Mahler measure. Compare \cite[Lemma~3.3]{Entropy} for a lattice of polynomials vanishing at one algebraic number. Here orthogonalization retains the entire common factor $G$, including multiplicities, and gives
\begin{equation}\label{eq:mahler}
                       J_N(G)\ge (N-d)\mm(G).
\end{equation}
Indeed the distance of $z^jG$ from the previous shifts is the least coefficient norm $\norm{GQ}_2$ over monic $Q$ of degree $j$. By Parseval and the geometric mean inequality on the unit circle this is at least $\exp(\mm(G)+\mm(Q))\ge\exp(\mm(G))$.

For an irreducible primitive factor of degree $a\ge3$ with a nonzero root that is not a root of unity, Voutier \cite[Theorem, p.~3 of the preprint]{Vou} gives log Mahler measure greater than $\tfrac14(\log\log a/\log a)^3$. For $a\le M$ a uniform lower bound is therefore $c(\log D/D)^3$, using eventual monotonicity and treating bounded degrees separately. In bounded degree, bounded Mahler measure bounds all coefficients by the elementary symmetric functions of the roots. Measure zero on the logarithmic scale would force a unit leading coefficient and all roots in the closed unit disk. In that case the monic polynomials with roots the positive powers of these roots have bounded integer coefficients, so each nonzero root is a root of unity. This also deals with degrees one and two.

Following the multiplicity argument of \cite[Section~5, (5)]{AO}, use \eqref{eq:mahler} and $N-d\ge M$ to bound $k$. Log Mahler measure is additive, so
\[
 k\ll\frac{J_N(G)D^3}{M(\log D)^3},\qquad
 \T_L\ll J_N(G)\left(1+\frac{rD^4}{M(\log D)^3}\right)+dD
\]
by \eqref{eq:penalty}. Thus $r\le CM(\log D)^3/D^4$ gives $J_N(G)+dD\gg_C\T_L$. The degree hypothesis in \eqref{eq:degree} gives this bound on $r\le d$ and also $dD=o(\T_L)$.
\end{proof}

\paragraph{An example with growing multiplicity.}
Take $d=\lfloor M/D^{1/4}\rfloor$, $k=\lfloor\sqrt D\rfloor$ and $G=(z-1)^L(z+1)^{d-L-k}(z-2)^k$. Then $r=3k$ for large $L$. Although $kdD/\T_L\to\infty$, we have $(d+kr)D=o(\T_L)$. Thus \eqref{eq:penalty} gives $J_N(G)\gg\T_L$ beyond the range of \eqref{eq:degree}. The right side of \eqref{eq:mahler} here is only $(2M-d)k\log 2$, of order $M\sqrt D=o(\T_L)$.

\clearpage
\section{What remains open}\label{sec:end}
Let $d(m)$ be the least degree of an integer polynomial of height one divisible by $(z-1)^m$, as in \cite[(2)]{BM}. Height is the maximum absolute coefficient. By \cite[Theorem 2.4]{BEK} and Corollary~\ref{cor:tern} (see also \cite[Section~3]{Yu}),
\[
                        m^2\ll d(m)\ll m^2\log m/\log\log m .
\]
For the lower bound strip any initial power of $z$. For the upper bound take $N=\lceil C m^2\log m/\log\log m\rceil$ with $C$ sufficiently large. Can the factor above $m^2$ be reduced further? A better count for binary inputs might help. For $P=1$ and the least admissible $t$, the factor $2t$ in \eqref{eq:lift} has order $\log M$. Can one obtain a comparable determinant characterization with absolute constants for binary inputs?

A separate question is whether $\log|\Sset_{L,L^2,L^2}|\asymp\T_L$. If this logarithm were $o(\T_L)$ along a sequence, the gcd from Section~\ref{sec:char} would satisfy
\[
        \frac{rD^4}{M(\log D)^3}\longrightarrow\infty,\qquad
        \frac{d\log D}{M}\longrightarrow0,\qquad
        k(G)\longrightarrow\infty .
\]
Indeed injectivity is excluded, so \eqref{eq:lift} with $t=3$ gives $J_{2M}(G)+dD=o(\T_L)$ for that gcd, proving the middle limit. The first follows from the estimate involving $r$ at the end of the proof of Theorem~\ref{th:det}, and the last from \eqref{eq:penalty} and $r\le d$. Even without assuming a smaller count, Theorem~\ref{th:count} excludes injectivity for large $L$, since $\T_L=o(M\log M)$. By \eqref{eq:d} it gives $d\ll M/\log D$. This argument does not give the smaller bound $M/D^6$ attained by the trial polynomial in Section~\ref{sec:upper}.

\phantomsection\pdfbookmark[1]{Research process and verification}{research}
\section*{Research process and verification}\label{sec:methods}
\begingroup\small
\noindent\textbf{Origin and human contribution.}
Apollo Huang directed the research and requested the reviews. The problem arose from studying binary representations for many polynomial queries. The proofs here are independent of any storage theorem.

\smallskip\noindent\textbf{Development.}
OpenAI Codex developed the arguments, compared the literature, drafted the text and wrote Python checks. This included the averaging, determinant characterization, grid and trimming arguments. Earlier model versions are unconfirmed.

\smallskip\noindent\textbf{Review and revisions.}
Three separate Codex instances began with earlier drafts in fresh contexts, ran independent checks and examined revisions. A fourth read the preceding draft in a fresh context, independently checked the proofs and finite examples, and supplied the limiting argument in Section~\ref{sec:char} when checking the sharper threshold. The drafting and reviewing instances used GPT-6. The drafting system developed the finite bound, the rank example and the application of the height inequality in Lemma~\ref{lem:trim}.

\smallskip\noindent\textbf{Limits.}
No independent human review or formal verification is reported. No proof depends on computations. Local Python checks cover finite cases, including exact displacement tests and floating-point trigonometric tests. No public software release is claimed.
\par\endgroup

\clearpage
\phantomsection\pdfbookmark[1]{References}{references}

\par\vfill
\noindent{\footnotesize\color{tone}This paper is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.\par}
\end{document}